\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Time-dependent effective range and cyclic memory in finite-time radial scattering},
  hidelinks,
  pdfcreator={LaTeX}}

\title{Time-dependent effective range and cyclic memory in finite-time radial scattering}
\author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
    \small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\enspace
    \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
  \hypersetup{pdfauthor={Lin Tao}}
\date{}

\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
We derive the first correction to finite-time zero-range evolution for real radial, finite-range Schr\"odinger potentials that follow a smooth path of simple zero-energy resonances. The rescaled inverse scattering length fixes the leading Robin problem. At order $L^{-1}$ the exterior correction is determined by the history of the resonant effective range: besides the time derivative of the boundary amplitude, a term proportional to the time derivative of the range is required. Direct inner--outer matching and a unitary error estimate give an $O(L^{-3/2})$ remainder for fixed smooth exterior packets. Equal inverse-length and range histories therefore give equal exterior complex amplitudes to first order despite different evolving interiors. A finite pulse in two explicit spherical wells has a nonzero baseline-subtracted complex amplitude difference proportional to the range difference. At exact resonance, a smooth cycle with the same scattering length, effective range, and shape coefficient as a stationary control changes the return probability at order \(L^{-3}\), with an \(O(L^{-4})\) remainder.
\end{abstract}

At a fixed instant the effective range describes the energy dependence of a scattering phase. During a pulse the probability stored inside the potential also changes. We ask which instantaneous scattering data suffice to predict the first correction outside the potential. Sections 2--5 derive the boundary law, Section 6 separates the interior shape from its range, and Section 7 tests the correction with a finite pulse. Section~\ref{matched-threshold-cycle} shows how a cycle changes the return probability even when three frozen threshold parameters agree.

\section{Model and result}\label{model-and-result}

Set \(\epsilon=L^{-1}\), \(s=t/L^2\in[0,1]\), \(x\) the physical radius,
\(y=\epsilon x\), \(d=\epsilon R\), and \(2\mu=\hbar=1\). A reduced
vector \(w(y)\) represents
\(\sqrt\epsilon\,w(\epsilon x)/(\sqrt{4\pi}x)\) in three dimensions.
Thus the reduced measure is \(dy\). For a concrete normalized exterior
packet choose \[
B(z)=\begin{cases}\exp(1-1/(1-z^2)),& |z|<1,\\0,& |z|\ge1,\end{cases}
\qquad f(y)=C B(20(y-1.05)),\quad C>0,\quad \int f^2dy=1.
\] Use the same \(f\) at both ends. Sections 1--5 allow any fixed normalized real \(f\in C_c^\infty(0,\infty)\). The proof covers the example pulse
\(b=10^{-5}(1+B(100(s-1/2)))\), its constant control, and any fixed
smooth real \(b\) on this interval.

For each path take real bounded radial potentials \(V_\epsilon(s,x)\)
supported in \([0,R]\) with \(V_0=V_*\) the unperturbed resonant path.
Here are explicit sufficient smoothness assumptions. Take uniform
\(C_s^4 L_x^\infty\) bounds and
\(\sup_s\|V_\epsilon-V_*\|_\infty=O(\epsilon)\). No smallness of the
derivatives of the resonant path is imposed. Let \[
T_\epsilon=-\partial_x^2+V_\epsilon,\qquad G_\epsilon=(T_\epsilon^{DD})^{-1}
\] on \((0,R)\) with uniformly bounded Dirichlet inverse, including at
zero tuning. Assume simple threshold resonance along \(V_*\) and assume the resonant half-line operators are nonnegative. The proof uses the interval inverse bound and unitarity, so it requires no spectral gap for the half-line evolution. Write \(\phi_\epsilon\) for the real solution of
\(T_\epsilon\phi_\epsilon=0\) with endpoints \(0,1\), and
\(\phi=\phi_0\). Exact frozen inverse scattering length \(-b(s)/L\)
means \[
\partial_x\phi_\epsilon(R)=\frac{\epsilon b}{1+\epsilon Rb},\qquad \partial_x\phi(R)=0 .
\] This follows by continuing the normalized exterior zero-energy
solution proportional to \(1+\epsilon bx\). The reduced evolution starts
at \(f\) with Dirichlet condition at zero and Hamiltonian \[
H_\epsilon=-\partial_y^2+\epsilon^{-2}V_\epsilon(s,y/\epsilon).
\] For each fixed \(\epsilon\) this is a smooth bounded perturbation of
the Dirichlet Laplacian with common domain. Its propagator is unitary.
Denote the exact vector by \(\Psi_\epsilon\).

\textbf{Exterior expansion.} Write \(c(s)=r_e^*(s)/2\). On the half-line let \(u,v\) solve the free
equation \(i w_s=-w_{yy}\) with initial values \(f,0\) and traces
\(q=u(s,0)\), \(p=v(s,0)\). The boundary conditions are \[
u_y(s,0)=bq,\qquad
\boxed{v_y(s,0)-bp=i c q'+\tfrac i2 c' q=:J.}
\] Primes denote time derivatives. With \(U=u+\epsilon v\), \[
\sup_s\|\Psi_\epsilon-U\|_{L^2(d,\infty)}=O(\epsilon^{3/2}),\qquad
\langle f,\Psi_\epsilon(1)\rangle
=\langle f,u(1)\rangle+\epsilon\langle f,v(1)\rangle+O(\epsilon^{3/2}).
\] The proof below constructs a joined vector with the same error on the
full half-line. Constants depend on the fixed paths and regularity
bounds. In particular, compare two paths with the same \(b,c\) on the common exterior \(y>\epsilon\max(R_1,R_2)\). Uniqueness of both traces gives identical \(u,v\), so the triangle inequality bounds the difference there by \(O(\epsilon^{3/2})\), uniformly in time.

\section{Physical length and Bethe
identity}\label{physical-length-and-bethe-identity}

Put \(I=\int_0^R\phi^2dx\). At fixed \(s\) normalize the regular
energy-\(k^2\) solution outside by \(\cos(kx)+(k\cot\delta)\sin(kx)/k\).
This normalization is regular at threshold since the zero-energy
exterior constant is nonzero. Analyticity in \(k^2\) follows from the
finite-interval initial-value equation and division by the nonzero
cosine coefficient. At resonance \(k\cot\delta=c k^2+O(k^4)\). The
coefficient \(w\) of \(k^2\) in the interior solves \(T_0w=\phi\),
\(w(0)=0\), with exterior continuation \(cx-x^2/2\). Green's identity
yields \[
I=[-\phi w_x+\phi_x w]_0^R=R-c,\qquad c=R-I,\qquad c'=-2\int_0^R\phi\phi_s\,dx .
\] These are physical lengths. Moving the bookkeeping radius out through
free space adds the same length to \(R\) and \(I\). No radial volume
weight enters this identity. It identifies a static parameter without
prescribing the dynamical boundary law.

\section{Causal phase and regularity}\label{causal-phase-and-regularity}

For \(\Re z>0\) use \(\kappa=\sqrt{-iz}\) with positive real part. A
free zero-initial solution with derivative drive \(g\) has Laplace
transform \(-e^{-\kappa y}\widehat g/\kappa\). In particular define \[
Ag(s)=\frac{e^{i\pi/4}}{\sqrt\pi}\int_0^s\frac{g(t)}{\sqrt{s-t}}dt,\qquad
Q(s)=\int_0^\infty\frac{e^{iy^2/(4s)}}{\sqrt{\pi i s}} f(y)dy .
\] The second expression is the Neumann trace from even reflection. The
unique causal traces satisfy \[
q=Q-A(bq),\qquad p=-A(bp+J).
\] For the readout one can use
\(\langle f,v(1)\rangle=-i\int_0^1 Q(1-t)(bp+J)(t)dt\) since \(f\) is
real and the Laplace transform of the Neumann boundary kernel is
\(-i e^{-\kappa y}/\kappa\). This fixes the complex phase without any
outgoing stationary-state convention.

The initial trace derivatives vanish through the available orders. For
\(Q\) this follows by repeated integration by parts on the packet
support. The Volterra series converges by the bound
\(\|b\|_\infty^n s^{n/2}/\Gamma(1+n/2)\) on the iterates applied to a
function of sup norm one. Differentiation commutes with \(A\) on flat
data, so the same inverse controls each successive differentiated
equation. Here \(\phi_\epsilon=x/R-G_\epsilon(V_\epsilon x/R)\), and the
resolvent identity and interval equation give uniform \(C_s^4 H_x^2\)
bounds and \(O(\epsilon)\) closeness in \(C_s^0 H_x^2\). Hence \(c\) is
\(C^4\), \(J\) and the drive of \(v\) are at least \(C^3\) with
vanishing initial jets through that order.

For clarity on finite smoothness, extend the drives past 1 with compact
support preserving three derivatives. On \(\Re z=1\) the transform of
the drive of \(v\) is \(O((1+|z|)^{-3})\). Inverting the displayed free
solution controls \(v,v_y,v_{yy},v_s,v_{ys}\) uniformly up to the
boundary. For \(v_{ss}\) the absolute integrand at high frequency is
\(O(|z|^{-3/2})\) as well. Spatial \(L^2\) bounds for the domain and
first time derivative follow with the extra factor
\((2\Re\kappa)^{-1/2}=O((1+|z|)^{1/4})\). The \(u\) drives are smooth to
all orders. These arguments only require finite-order initial vanishing
for \(v\).

\section{Moving interior and exact
interface}\label{moving-interior-and-exact-interface}

Set \(a=U(s,d)\), \(I_\epsilon=\int_0^R\phi_\epsilon^2dx\). In the
physical interior coordinate \(x=y/\epsilon\) use \[
W=a\phi_\epsilon+\epsilon^2 Z,\qquad
Z=iG_\epsilon\partial_s(a\phi_\epsilon).
\] The derivative acts on both factors. Since the inner Hamiltonian is
\(\epsilon^{-2}T_\epsilon\), the residual is exactly
\(i\epsilon^2 Z_s\), uniformly \(O(\epsilon^2)\) in physical
\(L^2(0,R)\), hence \(O(\epsilon^{5/2})\) in scaled norm. The value is
\(a\) at the edge. Green's identity with both endpoints of \(Z\) zero
gives \[
Z_x(R)=-i\int_0^R\phi_\epsilon\partial_s(a\phi_\epsilon)dx
=-i(I_\epsilon a'+I_\epsilon' a/2).
\] Reality and the fixed unit edge value are essential to this
reduction. It leaves no free phase at the edge. The scaled inner
derivative therefore equals \[
W_y(d)=\frac{b}{1+db}a-i\epsilon(I_\epsilon a'+I_\epsilon' a/2).
\]

To exhibit the matching, temporarily leave \(J\) unspecified. Taylor
expansion gives \[
a=q+\epsilon(p+Rbq)+O(\epsilon^2),\qquad
U_y(d)=bq+\epsilon(bp+J-iR q')+O(\epsilon^2).
\] Thus the derivative mismatch \(m=U_y(d)-W_y(d)\) has first-order
expression \[
m=\epsilon\{J-i(R-I)q'+i I' q/2\}
+i\epsilon\{(I_\epsilon-I)q'+(I_\epsilon'-I')q/2\}+O(\epsilon^2).
\] The first braces vanish precisely for the claimed source. In
particular the shift of the matching point cancels the apparent \(Rb^2\)
term. Dropping \(\phi_{\epsilon,s}\) would remove the \(I'\)
contribution at this very order.

Here is a quantitative repair that also covers tuning small only in
amplitude. For \(D=I_\epsilon-I\), uniform fourth derivatives and
\(\|D\|_\infty=O(\epsilon)\) imply
\(\|D^{(j)}\|_\infty=O(\epsilon^{1-j/4})\) for \(j=1,2\). Use a
one-sided four-point cubic interpolant with spacing \(\epsilon^{1/4}\)
toward the longer side of the interval and Taylor remainder of order
four. Therefore \(m=O(\epsilon^{7/4})\), \(m'=O(\epsilon^{3/2})\). To
check the latter without assuming excessive spatial derivatives,
differentiate the exact formula \[
m=U_y(d)-b a/(1+db)+i\epsilon(I_\epsilon a'+I_\epsilon'a/2).
\] In \(U_{ys}(d)\) expand \(u_{ys}\) to linear order and use
\(v_{ys}(d)=v_{ys}(0)+O(d)\) by \(v_{yys}=-i v_{ss}\). Also
\(a''=q''+O(\epsilon)\) by the bounds above. Thus the differentiated
Taylor remainder is \(O(\epsilon^2)\).

Choose a fixed real smooth compactly supported function \(\ell\) on
\([0,\infty)\) with \(\ell(0)=0\), \(\ell'(0)=1\) (spatial derivative).
Join \(W\) inside to \(U-m\ell(y-d)\) outside. Both the value and
derivative now agree exactly. The exterior repair has norm
\(O(\epsilon^{7/4})\) and residual norm bounded by
\(|m'|\|\ell\|+|m|\|\ell''\|=O(\epsilon^{3/2})\). The joined vector is
in the common Dirichlet \(H^2\) domain with no interface distribution.
At time zero \(f\) vanishes near the edge for small \(\epsilon\), as do
its spatial derivatives. The equations give \(a=a'=m=0\) there, so the
joined initial vector equals \(f\) exactly. Unitary Duhamel on \([0,1]\)
now proves the stated estimates. No end-of-pulse projection, waiting
time or endpoint phase adjustment is used.

\section{Independent probability
check}\label{independent-probability-check}

Removing the fictitious outer segment \([0,d]\) subtracts
\(\epsilon R|q|^2+O(\epsilon^2)\) from \(\|U\|^2\). The actual interior
adds \(\epsilon I|q|^2+O(\epsilon^2)\). With the controlled repair and
propagation error, \[
1=\|U\|^2-\epsilon c|q|^2+O(\epsilon^{3/2}).
\] Independently the free equation gives
\(d\|U\|^2/ds=2\operatorname{Im}(\overline{U(0)}U_y(0))\) with the trace
at the left endpoint. To first order this is \[
2\epsilon\operatorname{Im}(\bar q J)
=\epsilon(c|q|^2)' .
\] It integrates from the correct initial norm since \(q(0)=0\). In
particular a source \(icq'\) alone would miss \(\epsilon c'|q|^2\). Flux
alone could still allow a real multiple of \(q\) in the source. The
interior calculation rules it out. The norm comparison is an expansion
on these states, not a positive metric assertion for arbitrary boundary
data.

\section{Nonempty comparison class}\label{nonempty-comparison-class}

For a direct realization take \(\phi_b(x)=\sin(\pi x/(2R))\) on the
interval (the subscript here means base profile). Choose a nonzero real
smooth bump combination \(g\) supported strictly inside with
\(\int\phi_b g=0\). For example subtract two disjoint positive bumps
weighted to cancel this integral. Put \[
\phi_\pm=\phi_b\pm \lambda(s)g,\qquad
\lambda(s)=\lambda_0(1+B(4(s-1/2))),
\qquad V_{*,\pm}=\phi_{\pm,xx}/\phi_\pm
\] inside, zero outside, with a fixed sufficiently small positive
\(\lambda_0\) independent of \(L\). Both profiles are positive away from
zero, agree with the base near both endpoints, and extend by one. The
two shapes move by amounts independent of \(L\). Their common
\(I=R/2+\lambda^2\int g^2\) varies in time. The Dirichlet gap persists
by bounded perturbation of the base gap \(3\pi^2/(4R^2)\). The positive
solution gives nonnegativity by the ground-state identity
\(\int (|w_x|^2+V_*|w|^2)=\int\phi_\pm^2|(w/\phi_\pm)_x|^2\) first on
compact tests away from zero and then by form closure. The regular
solution is unique up to scale.

For the positive example \(b\), add \(\tau W_0\) with a fixed nonzero
nonnegative smooth interior bump. The derivative of the unit-edge
logarithmic derivative with respect to \(\tau\) at zero is
\(\int W_0\phi_\pm^2>0\) by Green's identity, uniformly on the compact
time interval. The implicit function theorem gives separate smooth
nonnegative \(\tau=O(\epsilon)\) attaining the exact same requested edge
slope. These perturbations preserve nonnegativity. This example realizes
distinct interiors even when the derivative of the common range is
nonzero.

\section{A finite-pulse test with two first-resonance square
wells}\label{a-finite-pulse-test-with-two-first-resonance-square-wells}

We now fix a single pair of finite-range models, exact inverse-length
controls, and a common real exterior packet. The general result gives
the form of the leading correction. The following direct square-well
calculation and causal phase bound exhibit a protocol with a nonzero
complex return signal. In this section only, \(R\) denotes the radius of
the particular well (the two radii may differ), and \(d=R/L\) is its
radius in scaled coordinates.

\subsection{Experiment and
normalization}\label{experiment-and-normalization}

Use \(2\mu=\hbar=1\), \(s=t/L^2\in[0,1]\), \(y=|x|/L\). The physical
initial and analyzing vector is
\(\psi_L(x)=L^{-1/2}f(y)/(\sqrt{4\pi}|x|)\). Write
\(B(z)=\exp(1-1/(1-z^2))\) for \(|z|<1\), zero elsewhere. Fix \[
f(y)=C B(20(y-1.05)),\quad C>0,\quad \|f\|_{L^2(dy)}=1,
\qquad h(s)=B(100(s-1/2)).
\] Set \(\eta=10^{-5}\), \(b_\theta=\eta+\theta h\),
\(0\le\theta\le\eta\). The pulse uses \(b_\eta\) and the control uses \(b_0=\eta\). The interpolation will only be used to
prove a bound. All limits keep \(\eta\) fixed.

For \(R=2,1\) take \(V=-z^2 R^{-2}{\bf1}_{|x|<R}\), with \(d=R/L\) and
\(z\) determined near \(\pi/2\) by \[
z\cot z=\frac{db}{1+db}.
\] Indeed the exterior frozen zero-energy solution is proportional to
\(1+by\), hence \(a^{-1}=-b/L\). The derivative of the left side at
resonance is \(-\pi/2\). Thus \(z=\pi/2+O(d)\) with all fixed positive
time derivatives \(O(d)\). The first threshold has a unique regular
radial solution constant outside in reduced coordinates. There is no
lower bound state by the nodeless threshold solution (or the first
Dirichlet--Neumann interval eigenvalue), and adding centrifugal energy
cannot lower it. The protocols lie strictly on the subcritical side.

At resonance, for physical momentum \(k\) the edge logarithmic
derivative is \(R^{-1}w\cot w=-Rk^2/2+O(k^4)\) with
\(w^2=(\pi/2)^2+R^2k^2\). Propagating the free solution back by \(R\)
gives \(k\cot\delta=Rk^2/2+O(k^4)\), so \(r_e^*(R)=R\). This static
calculation identifies the parameter only.

Let \(A_R[b]\) denote the return amplitude at \(s=1\) under the exact
reduced Dirichlet Hamiltonian \[
H_d(s)=-\partial_y^2-d^{-2}z(s)^2{\bf1}_{0<y<d}.
\] For fixed \(d\) the time-dependent perturbation is bounded and smooth
in operator norm, giving unitary propagation on a common domain. The
result is \[
(A_2[b_\eta]-A_2[b_0])-(A_1[b_\eta]-A_1[b_0])
=\frac{r_e^*(2)-r_e^*(1)}{2L}\,\mathcal C+O(L^{-3/2}),
\qquad
|\mathcal C|\ge 0.8\,\eta\left(\int f\right)^2\int_0^1 h(s)\,ds .
\]

\subsection{Outer fields and a computable
coefficient}\label{outer-fields-and-a-computable-coefficient}

On the full half-line solve \(i u_s=-u_{yy}\) and \(i v_s=-v_{yy}\) with
initial data \(f,0\) respectively and \[
u_y(0)=bq,\quad q=u(0),\qquad v_y(0)=br+i q',\quad r=v(0).
\] Here primes on traces denote time derivatives. Define
\(F[b]=\langle f,v(1)\rangle\), with conjugation on the first argument,
and \(\mathcal C=F[b_\eta]-F[b_0]\). The inner--outer matching below
gives a direct verification for these two wells.

For reproducibility let \(D\) have causal Laplace symbol
\(\kappa=\sqrt{-ip}\) with positive real part for \(\Re p>0\), and let
\[
Ag=D^{-1}g=\frac{e^{i\pi/4}}{\sqrt\pi}\int_0^s\frac{g(t)}{\sqrt{s-t}}dt,\qquad
K(s,y)=\frac{e^{iy^2/(4s)}}{\sqrt{\pi i s}},\quad Q=\int K(s,y)f(y)dy .
\] A zero-initial field driven by prescribed derivative \(g\) has
Laplace transform \(-e^{-\kappa y}\widehat g/\kappa\). Thus, writing
\(b\) also for multiplication, \[
q=(I+Ab)^{-1}Q,\qquad r=(I+Ab)^{-1}Dq,\qquad
Dq=P-bq,\quad P=DQ=-\int \partial_y K(s,y)f(y)dy .
\] These follow from \(D^2=-i\partial_s\) on flat data and
\(\widehat K=-i e^{-\kappa y}/\kappa\). In particular \[
F[b]=-i\int_0^1 Q(1-s)(br+i q')(s)\,ds .
\] All traces are smooth and flat initially. For \(Q,P\) integrate by
parts repeatedly in \(y\) away from zero. For the integral equations the
Abel operator has sup norm at most \(2/\sqrt\pi\) and commutes with
derivatives on flat functions. Successive substitutions converge in
every fixed derivative norm by induction (the highest derivative has the
same contraction, lower derivatives enter with smooth coefficients).
Spatial regularity up to zero follows also by extending each smooth flat
derivative drive past 1 with a smooth cutoff and inverting on
\(\Re p=1\). Its transform decays faster than every power, absorbing all
factors \(\kappa^m p^n\) and the spatial \(L^2\) factor
\((2\Re\kappa)^{-1/2}\). The free Neumann part uses the smooth even
extension. These bounds are uniform in \(\theta\).

\subsection{Direct finite-range error
estimate}\label{direct-finite-range-error-estimate}

Use \(U=u+(d/2)v\) outside. Put \(a_d=U(s,d)\), \(\xi=y/d\),
\(T_z=-\partial_\xi^2-z^2\), \[
\phi_z=\sin(z\xi)/\sin z,\qquad T_z\chi_z=\phi_z,\quad \chi_z(0)=\chi_z(1)=0.
\] The Dirichlet inverse is uniformly regular near \(\pi/2\) since its
first unshifted eigenvalue is \(\pi^2\). Green's identity gives
\(\chi_z'(1)=-\int_0^1\phi_z^2=-1/2+O(d)\) where this prime is spatial.
Start inside with \[
W=a_d\phi_z+d^2 i a_d'\chi_z .
\] The residual \((i\partial_s-d^{-2}T_z)W\) equals
\(i a_d\partial_s\phi_z-d^2\partial_s(a_d'\chi_z)=O(d)\) pointwise. In
particular the changing interior shape has been retained in the error
estimate.

The values match exactly. The inner derivative at \(d\) is \[
W_y(d)=\frac{b}{1+db}a_d-\frac d2 i a_d'+O(d^2).
\] Using \(u_{yy}=-i u_s\) and the outer conditions, \[
U_y(d)=bq+\tfrac d2 br-\tfrac d2 i q'+O(d^2),\qquad
a_d=q+dbq+\tfrac d2 r+O(d^2).
\] Thus \(m=U_y(d)-W_y(d)=O(d^2)\) also after one time derivative. This
cancellation fixes the sign and factor of the dynamic boundary source.

Add \(dm\,\xi(\xi-1)\) inside. It vanishes at both ends and supplies
exactly the missing physical scaled derivative \(m\). Its residual is
\(O(d)\) pointwise, including the potential. The joined field belongs to
the Dirichlet \(H^2\) domain, with no interface distribution. At \(s=0\)
it equals \(f\) exactly for \(d<1\), since all needed initial
derivatives vanish near the well. The residual has \(L^2(dy)\) norm
\(O(d^{3/2})\) by its support. Unitarity and Duhamel bound the state
error relative to this \textbf{joined} field by the same order
throughout the interval. At readout the interior is disjoint from \(f\),
giving \[
A_R[b]=\langle f,u(1)\rangle+\tfrac d2 F[b]+O(d^{3/2}).
\] There is no asymptotic switch-off or projection onto frozen
scattering states. The leading term cancels between wells for each
history separately. Replacing the joined field by the outer field
throughout the interior in a norm estimate would lose this precision.

\subsection{Excluding cancellation for the same real
packet}\label{excluding-cancellation-for-the-same-real-packet}

Write \([g,j]=\int_0^1 g(1-s)j(s)ds\) without conjugation. Causal
convolutions transpose to themselves under this pairing, as does
\(\partial_s\) on flat data by integration by parts. Multiplication by
\(b_\theta\) does too by time symmetry. Put
\(S=(I+Ab)^{-1}A=A(I+bA)^{-1}\), also symmetric. From the trace
equations \[
r=SD^2q,\qquad F=i[q,D^2q],\qquad
\partial_\theta q=-S h q,\qquad
\partial_\theta F=-2i[r,hq].
\] Indeed \(br+i q'=-(I+bA)^{-1}D^2q\), proving the second identity. The
inverse series can be differentiated in \(\theta\). The two terms in the
derivative add because both ends use the same real packet and the
protocol is symmetric.

Let \(M=\int f>0\) and \(\|g\|_*=\sup_{0<s\le1}\sqrt{s}|g(s)|/M\). Then
\[
\|A\|_*\le\sqrt\pi,\quad \|Q\|_*<0.57,\quad \|P\|_*<40.
\] The first bound uses the beta integral \(\pi\). For the last,
integrate by parts onto \(f\) and use \(\int|f'|=2C\),
\(M\ge0.05 e^{-1/3}C\). With \(\rho=2\eta\sqrt\pi<0.000036\) the
equations imply \[
\|q-Q\|_*\le 0.57\rho/(1-\rho)<0.000022,\qquad
\|r-P\|_*\le (40\rho+2\eta\cdot0.57/(1-\rho))/(1-\rho)<0.0015.
\] Consequently on \(0.49\le s\le0.51\), the product \(r(1-s)q(s)\)
differs from \(P(1-s)Q(s)\) by less than \(0.004M^2\) (use the two error
bounds and divide by \(\sqrt{s(1-s)}\)).

With \(t=1-s\) the integrand of \(-P(t)Q(s)\) against \(f(y)f(x)dy\,dx\)
is \[
\frac{y}{2t\pi\sqrt{ts}}\exp\left(i\left[\frac{y^2}{4t}+\frac{x^2}{4s}\right]\right).
\] Its modulus exceeds \(0.62\) and its phase lies between \(0.98\) and
\(1.24\) on the selected supports. After rotation by \(e^{-1.1i}\) its
real part exceeds \(0.60\). Thus \(\Re(-e^{-1.1i}r(t)q(s))>0.59M^2\)
throughout the pulse, uniformly in \(\theta\). Integrating the
derivative identity proves the stated weaker \(0.8\) bound. Indeed, the projection of \(\partial_\theta F\) onto the direction \(i e^{1.1i}\) exceeds \(2(0.59)M^2\int h\), so integration over \([0,\eta]\) cannot cancel. A nonzero derivative at the Neumann point alone would not establish this
fixed-protocol conclusion.

\section{A cyclic change not fixed by the frozen threshold data}\label{matched-threshold-cycle}

\subsection{Fixed experiment}\label{fixed-experiment}

Take \(2\mu=\hbar=1\), \(\epsilon=L^{-1}\), \(t=L^2s\), \(0\le s\le1\),
\(y=\epsilon x\) and \(d=\epsilon R\) with fixed physical radius
\(R>0\). A radial wave is
\(\sqrt\epsilon\,w(\epsilon x)/(\sqrt{4\pi}\,x)\), so the reduced norm
uses \(dy\). The exact state satisfies \[
i\partial_s\Psi_\epsilon=H_\epsilon(s)\Psi_\epsilon,\qquad
H_\epsilon(s)=-\partial_y^2+\epsilon^{-2}V(s,y/\epsilon),\qquad
\Psi_\epsilon(s,0)=0,\quad \Psi_\epsilon(0,y)=f(y).
\] Both experiments use the real packet \[
 B(z)=
 \begin{cases}\exp(1-1/(1-z^2)),& |z|<1,\\0,& |z|\ge1,\end{cases}
 \qquad f(y)=C_f B(20(y-1.05)),\qquad C_f>0,\quad \|f\|_2=1 .
\] The measured amplitude is
\(\mathcal A(L)=\langle f,\Psi_\epsilon(1)\rangle\), conjugate linear in
the first slot. The packet is supported in \([1,1.1]\), entirely
exterior for large \(L\). Both potentials vanish for \(x\ge R\). They
coincide near \(s=0\) and \(s=1\). There is no initial interior
excitation, change of time origin or final phase adjustment.

Write \(T=-\partial_x^2+V(s,x)\) on \((0,R)\) and \(G=(T^{DD})^{-1}\)
for the positive inverse with Dirichlet conditions at both ends. The
regular lift \(\phi\) satisfies \(T\phi=0\), \(\phi(0)=0\),
\(\phi(R)=1\), \(\phi_x(R)=0\). A dot denotes \(\partial_s\). All
interior products use \(dx\). Define \[
 I=\langle\phi,\phi\rangle,\qquad M=\langle\phi,G\phi\rangle,\qquad
 N=\langle\phi,G\dot\phi\rangle,\qquad D=\langle\dot\phi,G\dot\phi\rangle,\qquad
 \Gamma=\dot N-D .
\] Both \(I\) and \(M\) will be constant and common. The stationary
reference has \(\Gamma=0\).

\subsection{Frozen data and an exact family of
potentials}\label{frozen-data-and-an-exact-family-of-potentials}

Let \(\Lambda(E)\) be the derivative in the increasing \(x\) direction
at \(R\) of the regular solution at physical energy \(E=k^2\) with value
one at \(R\). For \(z=Gh\), Green's identity gives
\(z_x(R)=-\langle\phi,h\rangle\). The normalized solution is
\(\phi+EG\phi+E^2G^2\phi+O(E^3)\) by the Dirichlet resolvent expansion.
Thus \[
 \Lambda(E)=-I E-M E^2+O(E^3).
\] The uniform gap proved below gives this expansion in \(H^2\) for the
lift and hence also at the derivative trace. Matching the exterior
\(\cos(kx)+K(E)\sin(kx)/k\) gives \[
 K(E)=k\cot\delta(k)=
 \frac{\Lambda(E)\cos(kR)+k\sin(kR)}
 {\cos(kR)-\Lambda(E)\sin(kR)/k}
 =c E+P E^2+O(E^3),
\] \[
 c=R-I=\tfrac12r_e,\qquad P=R^3/3-R^2I+RI^2-M .
\] Here \(P\) denotes the coefficient of \(k^4\) itself. The constant
term is exactly zero, so the inverse scattering length vanishes.
Matching \(I,M\) at this same \(R\) therefore fixes the requested
threshold data, including any common convention for rescaling the shape
coefficient.

\textbf{Realizing the two constraints.} Use the positive base profile on
\(0<x\le R\) \[
 \phi_0(x)=\frac{\int_0^x B(u/R)\,du}{\int_0^R B(u/R)\,du}
\] and extend it by one. Put \(\rho_0=\phi_0^2\). Vary \(\rho=\phi^2\)
by smooth bumps supported strictly inside \((0,R)\), keeping \(\rho>0\)
for \(x>0\). Take \(\phi=\sqrt\rho\) there and set \(V=\phi_{xx}/\phi\)
inside, zero outside. The base is odd with nonzero slope on smooth
extension through zero, so this quotient is bounded and smooth there.
All derivatives of \(\phi_0-1\) vanish at \(R\). This gives actual
smooth potentials with the required edge data.

Every such positive lift gives a nonnegative half-line operator by the
identity \[
 \int (|w_x|^2+V|w|^2)\,dx=\int\phi^2 |(w/\phi)_x|^2\,dx
\] on compactly supported tests away from zero, followed by form
closure. There are no negative states. The unique regular zero-energy
solution up to scale is constant outside and fails to be in \(L^2\), a
simple resonance. The Dirichlet interval operator is also nonnegative
and has no zero mode since the regular lift has value one at \(R\).
Compact resolvent and continuity under bounded perturbations give a
uniform positive Dirichlet gap on a small closed parameter neighborhood.
Write \(I_0,M_0\) for the base values.

For \(F(x)=\int_0^x\rho(v)\,dv\) and \(w=G\phi\), the equation
\(-(\rho(w/\phi)_x)_x=\rho\) gives \[
 \frac{w(x)}{\phi(x)}=\int_x^R\frac{F(u)}{\rho(u)}\,du,\qquad
 I=F(R),\qquad M=\int_0^R\frac{F(u)^2}{\rho(u)}\,du.
\] The integration constant at zero vanishes by regularity. The ratio
\(F/\rho\) is \(O(x)\) there. For an interior bump \(\eta\) the
variations are \[
 \delta I=\int_0^R\eta(x)\,dx,\qquad
 \delta M=\int_0^R K_\rho(x)\eta(x)\,dx,\qquad
 K_\rho(x)=2\int_x^R \frac{F(u)}{\rho(u)}\,du-
 \left(\frac{F(x)}{\rho(x)}\right)^2 .
\] At \(R\), \(F/\rho=I\) and \((F/\rho)_x=1\), so
\((\partial_x K_{\rho_0})(R)=-4I_0<0\). Choose disjoint nonnegative
smooth bumps \(h_1,h_2\) of unit integral near, but strictly below,
\(R\) with distinct averages of \(K_{\rho_0}\). Choose two more nonzero
smooth bumps \(h_3,h_4\) in mutually disjoint intervals away from the
first two and the endpoints. For \[
 \rho=\rho_0+a_1h_1+a_2h_2+\lambda_1h_3+\lambda_2h_4
\] the Jacobian of \((I,M)\) in \((a_1,a_2)\) is invertible at zero. The
implicit function theorem gives smooth \(a_j(\lambda_1,\lambda_2)\)
vanishing at zero with \textbf{exactly} \((I,M)=(I_0,M_0)\) throughout a
small disk. Positivity persists by the compact bump supports. The last
two supports make the parametrization injective with injective
differential. Uniqueness of the lift also distinguishes the resulting
potentials.

For \(-1\le\tau\le1\) traverse \[
 \lambda(\tau)=\alpha\big(B(\tau),\,\tau B(\tau)\big)
\] with fixed sufficiently small \(\alpha>0\). This is a closed,
nonconstant curve with all endpoint derivatives zero. The ratio
\(\lambda_2/\lambda_1=\tau\) distinguishes interior times. Use
\(\tau=(s-1/2)/\sigma\) during the cycle and the base elsewhere, with
\(0<\sigma<1/4\) fixed in Section~\ref{a-nonzero-complex-return-for-the-fixed-packet} independently of \(L\). The
reference stays at \(\lambda=0\) for all \(s\).

\subsection{Dynamic edge derivative and boundary
translation}\label{dynamic-edge-derivative-and-boundary-translation}

Let \(U(s,y)\) be a smooth free exterior approximation continued to
\(y=0\), and take the actual edge value \(a(s)=U(s,d)\). Put
\(\mathcal E=i\partial_s\) and, in physical coordinates inside, set \[
 Z_0=\phi a,\qquad Z_1=G\mathcal E Z_0,\qquad
 Z_2=G\mathcal E Z_1=-G\partial_s[G\partial_s(\phi a)],\qquad
 W=Z_0+\epsilon^2Z_1+\epsilon^4Z_2 .
\] Both corrections have zero endpoint values. Since
\(TZ_j=\mathcal E Z_{j-1}\) for \(j=1,2\), the exact interior residual
is \[
 (\mathcal E-\epsilon^{-2}T)W=\epsilon^4\mathcal E Z_2 .
\] The second correction is essential. Stopping at \(Z_1\) would leave
an \(O(\epsilon^{5/2})\) scaled norm estimate, too large here.

By the Green identity above, the inner derivative in the
increasing \(y\) direction is \[
 \epsilon^{-1}W_x(R)
 =-i\epsilon(I\dot a+\tfrac12\dot I a)
 +\epsilon^3\langle\phi,\partial_s[G\partial_s(\phi a)]\rangle .
\] The plus sign in the last term comes from the two time factors \(i\)
and the minus sign of the Dirichlet derivative trace. Expanding the
product, using reality and self-adjointness, gives \[
 \langle\phi,\partial_s[G\partial_s(\phi a)]\rangle
 = M\ddot a+\dot M\dot a+(\dot N-D)a .
\] Indeed the coefficient of \(\dot a\) is
\(\langle\phi,\partial_s(G\phi)\rangle+N=\dot M\), while
\(\langle\phi,\partial_s(G\dot\phi)\rangle=\dot N-D\). This includes the
derivative of \(G\). With \(I,M\) fixed the inner derivative reduces to
\[
 -\epsilon I\mathcal E a-\epsilon^3 M\mathcal E^2a+\epsilon^3\Gamma a .
\] In particular \(\int_0^1\Gamma\,ds=-\int_0^1D\,ds<0\) for a
nonconstant cycle. A packet weights this integral nonuniformly, so this
fact alone would be insufficient.

Write \(p=U(s,0)\) and \(h=U_y(s,0)\). Since \(U_{yy}=-\mathcal E U\),
Taylor expansion through the free segment gives \[
 \begin{aligned}
 a&=p+d h-\tfrac12 d^2\mathcal E p+O(d^3),\\
 U_y(s,d)&=h-d\mathcal E p-\tfrac12d^2\mathcal E h
                +\tfrac16d^3\mathcal E^2p+O(d^4).
 \end{aligned}
\] The construction below allows these expansions with any fixed number
of time derivatives. Thus the mismatch
\(m=U_y(s,d)-\epsilon^{-1}W_x(R)\) is \[
 \begin{aligned}
 m={}&h-\epsilon c\mathcal E p
       +\epsilon^2(IR-R^2/2)\mathcal E h\\
 &+\epsilon^3\big[(R^3/6-IR^2/2+M)\mathcal E^2p-\Gamma p\big]
       +O_{C_s^1}(\epsilon^4).
 \end{aligned}
\] Substituting the leading \(h=\epsilon c\mathcal E p+O(\epsilon^2)\)
into the third term gives the required origin relation \[
 h=\epsilon c\mathcal E p+
 \epsilon^3(P\mathcal E^2p+\Gamma p)+O(\epsilon^4).
\] The coefficient \(P\) is exactly the frozen one derived above. For a
stationary mode of scaled energy \(\omega\) this gives
\(\epsilon c\omega+\epsilon^3P\omega^2\), as required by
\(\epsilon^{-1}K(\epsilon^2\omega)\) to this order. The new real
multiplier contributes no direct imaginary flux
\(2\operatorname{Im}(\bar p\Gamma p)\).

\textbf{Radius and phase.} Extending the interval by a fixed free length
\(\ell\) adds \(\ell\) to \(I\) and, by the integral for \(M\), adds
\(I^2\ell+I\ell^2+\ell^3/3\) to \(M\). These shifts leave \(c,P\)
invariant. Also \(G\dot\phi\) has both zero value and derivative
\(-\langle\phi,\dot\phi\rangle=-\dot I/2=0\) at \(R\). Its extension by
zero solves the enlarged Dirichlet problem, since \(\dot\phi\) vanishes
in the added segment. Thus \(N,D,\Gamma\) are unchanged. Unit edge value
fixes the real lift. Rephasing a lift and inversely rephasing its
coefficient preserves the product \(Z_0\) and hence both corrections
when derivatives act on the full product. A time-dependent rephasing of
the whole state would also change the bulk generator. Section~\ref{a-nonzero-complex-return-for-the-fixed-packet} checks
this distinction directly with a return probability.

\subsection{Controlling the exact
evolution}\label{controlling-the-exact-evolution}

Define four free solutions \(u_j\) on \(y>0\),
\(i\partial_s u_j=-\partial_y^2u_j\), with \(q_j(s)=u_j(s,0)\). Take
\(u_0\) to have Neumann boundary condition and initial packet \(f\), and
give \(u_1,u_2,u_3\) zero initial data. In order, prescribe their
spatial derivatives at zero by \[
 \begin{aligned}
 g_1&=c\mathcal E q_0,\\
 g_2&=c\mathcal E q_1,\\
 g_3&=c\mathcal E q_2+P\mathcal E^2q_0+\Gamma q_0 .
 \end{aligned}
\] Then \(U=\sum_{j=0}^3\epsilon^ju_j\) satisfies the origin relation to
\(O(\epsilon^4)\) with derivatives. This finite recursion avoids any
assumption about well-posedness of an exact boundary problem containing
higher time derivatives.

Here are regularity and causality details. By even free propagation, \[
 q_0(s)=Q(s)=\int_0^\infty
 \frac{e^{iy^2/(4s)}}{\sqrt{\pi i s}} f(y)\,dy,\qquad \sqrt i=e^{i\pi/4}.
\] The even extension of \(f\) is smooth, compactly supported and zero
near zero. All time derivatives of \(q_0\) vanish initially by the free
equation. For a zero-initial solution \(v\) with derivative \(g\), the
Laplace transform with \(\Re z>0\) gives \[
 \widehat v(z,y)=-\frac{e^{-\kappa y}}{\kappa}\widehat g(z),
 \qquad \kappa=\sqrt{-iz},\quad \Re\kappa>0 .
\] Its trace is \(-e^{i\pi/4}\int_0^s g(r)(s-r)^{-1/2}dr/\sqrt\pi\). On
smooth data flat at zero, every time differentiation passes through the
convolution to \(g\), preserving flatness. Inductively all drives are
smooth and flat at zero. Extend them smoothly with compact support past
\(1\) for inversion, without changing the causal solutions through
\(1\). On \(\Re z=1\) their transforms decrease faster than any power.
Differentiation costs only powers of \(z,\kappa\) and the spatial
\(L^2\) norm of \(e^{-\kappa y}\) is
\((2\Re\kappa)^{-1/2}=O((1+|z|)^{1/4})\). Inversion therefore bounds
every fixed mixed derivative in sup norm and spatial \(L^2\) uniformly
on \([0,1]\). The initial jets of the zero-initial solutions vanish by
their equations and smoothness. These estimates justify the Taylor
remainders and give \[
 \|m\|_{C^1[0,1]}=O(\epsilon^4).
\]

The smooth bounded potential path and uniform Dirichlet gap give bounded
derivatives of \(G:L^2\to H^2\) by \(\dot G=-G\dot V G\) and the
interval equation. The lift is smooth by construction. Hence
\(\mathcal E Z_2\) stays bounded in \(L_x^2(0,R)\) uniformly in
\(s,\epsilon\). The inner residual in \(L_y^2(0,d)\) is
\(O(\epsilon^{9/2})\), including the factor \(\sqrt\epsilon\) from
\(dy=\epsilon\,dx\).

Choose a fixed smooth compactly supported \(\chi\) on the closed
half-line with \(\chi(0)=0\), \(\chi_y(0)=1\). Join \(W(s,y/\epsilon)\)
for \(y<d\) to \[
 U(s,y)-m(s)\chi(y-d)\qquad (y\ge d).
\] Call the joined vector \(Y\). Its value and first spatial derivative
agree exactly at \(d\). It lies in the common Dirichlet domain
\(H^2\cap H_0^1\) with no distribution at the interface. Its initial
state is exactly \(f\) since all needed jets vanish near \(d<1\) at time
zero. The exterior residual is \(-i\dot m\chi-m\chi_{yy}\), of norm
\(O(\epsilon^4)\). For each fixed \(\epsilon\), the smooth bounded
time-dependent perturbation of the Dirichlet Laplacian generates unitary
evolution. Duhamel gives \[
 \sup_{0\le s\le1}\|\Psi_\epsilon(s)-Y(s)\|_2
 \le\int_0^1\|(i\partial_s-H_\epsilon)Y\|_2\,ds
 =O(\epsilon^4).
\] Removing the exterior repair costs another \(O(\epsilon^4)\). Thus
for each of the two fixed paths \[
 \boxed{\displaystyle
 \sup_{0\le s\le1}\|\Psi_\epsilon(s)-U(s)\|_{L^2(d,\infty)}
 = O(\epsilon^4)=o(\epsilon^3).}
\] Constants can depend on the chosen cycle and its duration in \(s\).
No assertion requires a uniform estimate over shrinking durations.

\subsection{A nonzero complex return for the fixed
packet}\label{a-nonzero-complex-return-for-the-fixed-packet}

The two paths give identical \(u_0,u_1,u_2\). Their \(u_3\) difference
has zero initial data and derivative drive \(\Gamma Q\). In the Laplace formula of Section~\ref{controlling-the-exact-evolution} the transform of \(e^{iy^2/(4s)}/\sqrt{\pi i s}\)
is \(-i e^{-\kappa y}/\kappa\). Thus the response to a derivative drive
is \(-i\) times convolution with this kernel. Pairing with the same real
\(f\) at time one gives \[
 \begin{aligned}
 C_\sigma&=-i\int_0^1 H(s)\Gamma(s)\,ds
        =i\int_0^1 \big[H(s)D(s)+\dot H(s)N(s)\big]\,ds,\\
 H(s)&=Q(1-s)Q(s).
 \end{aligned}
\] There is no conjugation of either forward kernel. The endpoint term
vanishes since \(N\) vanishes near both endpoints. In particular it
would be incorrect to discard \(\dot N\) before pairing with the packet.

Along the curve from Section~\ref{frozen-data-and-an-exact-family-of-potentials} in parameter \(\tau\) let
\(n=\langle\phi,G\partial_\tau\phi\rangle\),
\(j=\langle\partial_\tau\phi,G\partial_\tau\phi\rangle\) and
\(J=\int_{-1}^1 j\,d\tau>0\). Strict positivity follows from the
Dirichlet gap and the nonconstant curve. During the cycle \(N=n/\sigma\)
and \(D=j/\sigma^2\). Consequently \[
 \sigma C_\sigma=i\int_{-1}^1
 [H(1/2+\sigma\tau)j(\tau)+\sigma\dot H(1/2+\sigma\tau)n(\tau)]\,d\tau
 \longrightarrow Z=iJ Q(1/2)^2 .
\] This limit selects a single fixed path \emph{before} taking \(L\)
large. In fact, \(\dot H(1/2)=0\) by symmetry, so \[
 |\sigma C_\sigma-Z|\le \sigma^2
 \sup_{[1/4,3/4]}|\ddot H|
 \left(J/2+\int_{-1}^1|n(\tau)|\,d\tau\right).
\]

The phase can be checked without numerical quadrature. Since \(f\) is
nonnegative and \(1\le y\le1.1\) on its support, \(Q(1/2)\) is a
positive superposition of phases between \(0.5-\pi/4\) and
\(0.605-\pi/4\) radians. Hence \(Z\ne0\) with argument in \([1,1.21]\).
The leading common amplitude \(A_0=\langle f,u_0(1)\rangle\) equals \[
 \frac{1}{\sqrt{4\pi i}}
 \iint_{(0,\infty)^2} f(y)f(z)\,2\cos(yz/2)\,e^{i(y^2+z^2)/4}\,dy\,dz .
\] The cosine is positive on the packet support. Thus \(A_0\ne0\) with
argument also in \([0.5-\pi/4,0.605-\pi/4]\). The largest possible angle
between \(Z\) and \(A_0\) is \(1.21-0.5+\pi/4<\pi/2\). In particular
\(\operatorname{Re}(\overline{A_0}Z)>0\).

Choose any \(0<\sigma<1/4\) for which the displayed error bound is less
than \(\operatorname{Re}(\overline{A_0}Z)/(2|A_0|)\). Such fixed widths
exist. Now set \(C=C_\sigma\). Section~\ref{controlling-the-exact-evolution} and the support of \(f\) give,
for the \textbf{exact} evolutions, \[
 \begin{aligned}
 \mathcal A_{\rm cycle}-\mathcal A_{\rm stat}
 &=L^{-3}C+O(L^{-4}),\\
 |\mathcal A_{\rm cycle}|^2-|\mathcal A_{\rm stat}|^2
 &=2L^{-3}\operatorname{Re}(\overline{A_0}C)+O(L^{-4}),
 \qquad \operatorname{Re}(\overline{A_0}C)>0 .
 \end{aligned}
\] This rules out even an unobserved overall phase as an explanation.
The duration in physical time is \(2\sigma L^2\) in the same experiment
of total duration \(L^2\). The effect depends on the rate of traversal
and need not occur for every packet or cycle.

\subsection{What the comparison
establishes}\label{what-the-comparison-establishes}

\begin{itemize}

\item
  Avron, Elgart, Graf and Sadun already show the limits of frozen
  scattering data. Their solvable one-channel translation model has free
  generator \(-i\partial_x\). Its frozen phase sees the integral of the
  potential, whereas the leading dynamical error can depend on an
  independent odd part. They also discuss the distinction between that
  error and the leading energy shift. See
  \href{https://doi.org/10.1063/1.1476952}{\emph{Time-energy coherent
  states and adiabatic scattering}, J. Math. Phys. \textbf{43},
  3415--3424 (2002)},
  \href{https://arxiv.org/pdf/math-ph/0202021}{Sections 6--8, especially
  (6.7) and (7.4)--(7.5)}.
\item
  Thomas, Karzig, Kusminskiy, Zaránd and von Oppen express the first
  correction beyond the frozen term in the Wigner transform of the
  dynamical scattering matrix as an \(A\)-matrix linear in the slow
  velocities. Their formula uses energy derivatives of frozen scattering
  states and the potential variation. In the usual spinless one-channel
  reciprocal basis, the two terms in their (17) cancel for a real scalar
  perturbation. Indeed, with \(\psi^-=(\psi^+)^*\) the two integrands
  reduce to the same product
  \((\partial_E\psi^+)(\partial_\nu V)\psi^+\). The present \(\dot N-D\)
  instead involves acceleration and terms quadratic in rates. The power
  \(L^{-3}\) comes from the joint threshold and time scaling, including
  conversion of the physical derivative to the \(y\) derivative. See
  \href{https://arxiv.org/pdf/1209.0620}{\emph{Scattering theory of
  adiabatic reaction forces due to out-of-equilibrium quantum
  environments}, Phys. Rev.~B \textbf{86}, 195419 (2012), Section II.B,
  (15)--(17), (25) and (30)}.
\end{itemize}

The one-channel reciprocal cancellation is also consistent with
\href{https://arxiv.org/abs/cond-mat/0502106}{Moskalets and Büttiker,
Eq. (23)}. The comparison here fixes the frozen threshold data only
through the shape coefficient. It does not identify or compare full
frozen scattering matrices, and the exterior error is for a cycle with
its duration fixed before taking the long-time limit.

\section{Related work and scope}\label{related-work-and-scope}

\begin{itemize}
\item
  \href{https://doi.org/10.1103/PhysRev.76.38}{Bethe, Phys. Rev.~76, 38
  (1949)} is the static effective-range reference. Section 2 derives its
  threshold normalization directly.
\item
  \href{https://arxiv.org/pdf/1211.3657}{A. V. Flegel et al., Analytic description of elastic electron-atom scattering in an elliptically polarized laser field, arXiv:1211.3657}, Eqs. (7), (11)--(12), is a close
  time-dependent effective-range precedent. Its Floquet boundary
  expansion already contains a time derivative of the amplitude
  multiplied by a field-free range parameter. The external laser varies
  while that parameter is fixed. This establishes a precedent for the
  derivative structure but does not test the coefficient of a moving
  interior norm.
\item
  \href{https://arxiv.org/pdf/1704.01089}{A. G. Sykes, H. Landa and D. S. Petrov, Two- and three-body problem
  with Floquet-driven zero-range interactions, arXiv:1704.01089} varies
  the scattering length and extracts an emergent Floquet resonance
  width/range. That low-energy parameter of the driven problem differs
  from the instantaneous physical \(r_e^*(s)\) here.
\item
  \href{https://arxiv.org/pdf/2509.03567}{A. Journeaux et al., Two-Body Contact Dynamics in a
  Bose Gas near a Fano-Feshbach Resonance, arXiv:2509.03567} studies
  rapid optical quenches, narrow-resonance range effects and molecular
  dissipation in a two-channel description. It provides a dynamical
  comparison outside the real scalar assumptions.
\item
  The estimate following (2.80) in the work of
  \href{https://arxiv.org/pdf/1904.11012}{R. Carlone et al.}
  concerns convergence to time-dependent point interactions. Its error
  bound leaves the first-order exterior coefficient unresolved.
\item
  \href{https://arxiv.org/abs/1611.05412}{D. Hudson Smith,
  arXiv:1611.05412}, Chapter 6, treats periodically modulated
  square-well and contact models and Floquet effective ranges.
  \href{https://doi.org/10.1103/47xs-223h}{Dauer, Pelster and Eggert,
  Phys. Rev.~Lett. 135, 033402 (2025)} analyze a periodically driven
  zero-range problem. Those asymptotic periodic settings are distinct
  from the finite-time complex amplitude and error term established
  here.
\end{itemize}

The first-order statement concerns exterior propagation of a fixed
smooth incident packet. Equal histories need not imply equal internal
states. The result does not cover independent core excitation, a closing
interior gap, complex or multichannel interactions, nonuniformly fast
shape evolution, or a general higher-order expansion. Section~\ref{matched-threshold-cycle} treats a fixed smooth cycle at exact resonance. The two-well pulse test
concerns a complex amplitude, not a probability or an experimentally
calibrated minimum scale.

\section*{Declarations}
Funding: None. Conflicts of interest: None.

Data availability: All derivations are given in the article. No empirical data were used.

AI assistance: The author directed the research through conversations with an AI assistant. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author checked and understood some, but not all, parts of the work.
\end{document}